\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting points in three and four variables over sparse localisations},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Counting points in three and four variables\\over sparse localisations of the integers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a recursive subring of the rationals over which a
ternary sextic and a four-variable polynomial of degree twelve each
have as many solutions as a given program has distinct outputs.
The equations are quadratic in the index, and the inverted primes
can be arbitrarily sparse.
Nine simultaneous prime values add two pairs of units at distance
twenty-four, and a real inequality forces them to match.
Three congruences select a unique representation on each of two circles.
In a homogeneous integer formulation, replacing even one of three
prime membership tests by congruences admits solutions at every index.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote the manuscript and ran the example checks.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage

\section{Introduction}

A sphere with a rational pole has a simple parametrisation.
Over a subring of \(\Q\), the same parametrisation need not
respect denominators. We construct a family of smooth rational
surfaces on which the number of allowed points can be zero,
one, any prescribed finite number or infinity, according to the
outputs of a program. One subring works for all programs.

Two conditions on the first coordinate \(x\) make this possible.
Both \(x\) and \(x-24\) must be units, and \(x\) must lie in an
interval of length eighteen depending on the input. To use a
single equation we move the centre of a circle by the reciprocal
of \(x(x-24)\). Clearing this denominator forces it to be a unit.
The squared radius cuts out the interval. The remaining problem
is to obtain precisely one allowed point on each nonempty circle.
Figure~\ref{fig:steps49} gives the first example.

\begin{figure}[htbp]
\centering
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcl@{}}
\toprule
Condition on \(a,b\) & Count & Remaining pairs \\
\midrule
\(a^2+b^2=733\cdot1193\) & 16 & signs and orders of \((287,890),(415,838)\)\\
\(a/q\equiv1\bmod4\)&4&\((287,\pm890),(415,\pm838)\)\\
\(b/q\equiv2\bmod8\)&2&\((287,-890),(415,838)\)\\
\(a\equiv b\bmod3\)&1&\((415,838)\)\\
\bottomrule
\end{tabular}
\caption{Choosing one point above \(x=-2659/107\). Here \(q=107\),
\(a=qY\) and \(b=qV\). Each row keeps all preceding conditions.}
\label{fig:steps49}
\end{figure}

\subsection{Previous work}

Poonen~\cite{Poonen03} obtained undecidability by inverting
a recursive set of primes of density one. Poonen and
Shlapentokh~\cite{PS35} gave Diophantine models over large
subrings of number fields. Eisentr\"ager, Everest and
Shlapentokh~\cite{EES} treated complementary subrings.
Miller~\cite[Theorem 4.1]{RM19} constructed a set of primes in
each Turing degree for which the halting problem relative to
that set reduces one-to-one to polynomial solubility over the
associated subring. We ask how much of the computation can be
realised by counting points on one fixed polynomial family.

Sun and Xie~\cite[Theorem 1.1]{SX} give a representation with
three arbitrary integers and one nonnegative integer, and a
representation with five arbitrary integers. Their coefficient
ring and the domains of their unknowns matter. Here the three
unknowns range over a chosen localisation. In our four-integer
form there is a computable prime restriction on the positive
last coordinate. Removing that restriction gives points for
every input. The problem with three or four unrestricted
integer unknowns remains open in this work.

The earlier plane cubic construction in the accompanying
manuscript~\cite{Comp49} varies the distance between two units.
Its polynomial parameter argument uses an effective \(abc\)
estimate. Keeping the distance fixed permits a different bound.
We include the bounded-support argument based on
Zhang~\cite{ZRad36} and Pasten~\cite{Pasten36}. It gives
subpolynomial growth of the exponents in each search. The
linear forms theorem~\cite{TT36} supplies enough prime pairs
even after we impose two extra primality conditions. The
extra variable compared to the plane cubic pays for the circle.

\subsection{Main results}

For a set \(S\) of primes let \(R_S=\Z[1/p:p\in S]\).
For a program \(i\) and input \(e\), set
\(n=(i+e)(i+e+1)/2+e\). Let \(X_n\) and \(M_n\) be the
hypersurfaces in~\eqref{eq:F49} and~\eqref{eq:G49}.
The parameter \(n\) enters with degree two. In the raw inputs
\(i,e\) the coefficients have degree at most four.

\begin{restated}{th:interval49}
For any prescribed unbounded nondecreasing computable bound
on the number of inverted primes up to each height, there is
a recursive support within that bound on which \(X_n\) has one
point per distinct output. The same count holds for first
coordinates on \(M_n\). The construction relativises to every
oracle with one bit test per prime.
\end{restated}

\begin{restated}{th:dense49}
For both families, deciding whether the allowed points are
Zariski dense is \(\Pi^0_2\)-complete relative to the oracle.
Every infinite subset of the allowed points on \(X_n\) is
already dense in \(X_n\).
\end{restated}

\begin{restated}{th:integer49}
With a recursive choice of support the homogenisation of
\(F_n\) gives the exact output count in four integer variables
when the fourth is a product of three distinct support primes.
\end{restated}

\begin{restated}{th:fields49}
The same two sets of first coordinates persist on passing to
localised orders in infinitely many real quadratic fields,
chosen simultaneously with the primes.
\end{restated}

\begin{restated}{th:pair49}
There is a simultaneous choice of the rings above on which
the four-variable equation~\eqref{eq:pair49} has precisely
one solution per distinct output. Every infinite subset of
these solutions is Zariski dense in the threefold.
\end{restated}

\begin{restated}{th:replace49}
In the integer formulation, adjoining one of a specified
infinite set of primes adds exactly one solution at its
designated index and leaves every other index unchanged.
The prime can have any rank among the three factors of the
denominator and can agree to any prescribed modulus with
an allowed replacement.
\end{restated}

The first construction uses five prime values for one pair
of units. The last section uses nine for two pairs. The
second construction retains the original ternary equation.

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\section[Counting with a polynomial parameter]{Exact counts on rational surfaces with a polynomial parameter}
\label{sec:unit49}

For a set \(T\) of primes greater than three congruent to three
modulo eight write \(R_T=\Z[1/p:p\in T]\). Write \(\mathcal P\)
for the full set of these primes. We use a single list
\begin{equation}\label{eq:list49}
 \mathcal U(T)=\{x\in R_T:x,x-24\in R_T^\times,\ x\equiv1\bmod 3R_T\}.
\end{equation}
Only the interval in which we look for \(x\) will vary.
For \(n\in\mathbb N=\{0,1,\ldots\}\) put
\begin{align}
 d&=24n+18,& H_n(x)&=(-x-d)(x+d+18),& P(x)&=x(x-24),\notag\\
 x&=3Z+1,& U&=2+4u,& V&=10+16u+24v.\label{eq:change49}
\end{align}
Define two integer polynomials, writing \(P=P(x)\),
\begin{align}
 F_n(Z,u,v)&=(PU-1)^2+P^2(V^2-H_n(x)),\label{eq:F49}\\
 G_n(Z,u,v,w)&=F_n(Z,u,v)+P^2w^2.\label{eq:G49}
\end{align}
Both have degree six in the unknowns and degree two in \(n\).
We denote their zero sets by \(X_n\) and \(M_n\).

At a point over any ring, reducing either equation modulo \(P\)
gives \(1=0\) in the quotient. Thus \(P\) is a unit. Over \(\Q\)
the substitution \(Y=U-1/P\) identifies the hypersurfaces with
the opens \(P\ne0\) on the respective spheres
\[
           (x+d+9)^2+Y^2+V^2=81,\qquad
           (x+d+9)^2+Y^2+V^2+w^2=81 .
\]
They are smooth, geometrically integral and rational by projection
from a rational pole. Over the reals the entire sphere lies in this
open. The real points are compact, since the inverse change is
continuous there. In particular neither hypersurface admits a
nonconstant polynomial map from the real affine line. A polynomial
automorphism cannot eliminate an unknown, since a free coordinate
would give such a map.

Fix a universal list of deterministic oracle programs.
Let \(W^C_{i,e}\) be the set of distinct natural numbers printed
by program \(i\) on input \(e\) with oracle \(C\subseteq\mathbb N\).
Use the bijection
\[
                   n(i,e)=(i+e)(i+e+1)/2+e .
\]
After this substitution even \(d\) has integral polynomial
coefficients. No exponential encoding of the input will be needed.

\begin{theorem}\label{th:interval49}
Given a computable nondecreasing unbounded function
\(b:\mathbb N\to\mathbb N\), there is a recursive
\(\Omega\subseteq\mathcal P\) with
\[
     \#(\Omega\cap[1,t])\le b(t)\quad(t\ge1,\ t\in\mathbb N),
       \qquad \sum_{p\in\Omega}p^{-\eta}<\infty\quad(\eta>0).
\]
For every \(C\) there is \(S_C\subseteq\Omega\) such that membership
of a prime is a computably specified constant or a test of one bit
of \(C\). Conversely a computable injection reduces \(C\) to \(S_C\).
Put \(R=R_{S_C}\). For every \(i,e\) and \(n=n(i,e)\),
\begin{equation}\label{eq:count49}
       \#X_n(R)=\#\{3Z+1:(Z,u,v,w)\in M_n(R)\}=\#W^C_{i,e}.
\end{equation}
The map to \(x\) on \(X_n(R)\) is injective and has the same image.
This image meets each thin subset of \(\mathbb A^1(\Q)\) in only
finitely many points. Every infinite subset of \(X_n(R)\) is
Zariski dense in \(X_n\).

Finite changes of \(S_C\) within \(\mathcal P\) preserve \(X_n(R)\)
and the projected set for \(M_n(R)\) for all sufficiently large
\(n\), with a computable threshold depending only on the finite
set of permitted changes and the construction.
\end{theorem}

\begin{example}\label{ex:point49}
Take \(n=0\), \(q=107\), \(A=2659\), \(B=A+24q=5227\).
The two positive distances from \(A\) to the ends of
\([18q,36q]\) are the primes \(733,1193\). For \(x=-A/q\),
\[
        q^2 H_0(x)=733\cdot1193=415^2+838^2.
\]
Taking \(Y=415/q,\ V=838/q\) gives
\[
 (Z,u,v)=\left(-\frac{922}{107},\
 \frac{698710559}{1487149451},\
 -\frac{600160105}{1487149451}\right).
\]
Indeed \(P=13898593/11449\) and
\(U=5769141138/1487149451\). This verifies a point and its
denominators. We will prove uniqueness over this \(x\) without any
assertion about the other entries of the unit list for this example.
\end{example}

\subsection{A unique point over a prescribed abscissa}

Write \(I_n=[-d-18,-d]\). The closed intervals are disjoint,
with a gap of six. For any \(T\subseteq\mathcal P\) an \(R_T\)-point
of either equation necessarily has \(x\in\mathcal U(T)\cap I_n\).
Once \(x\) belongs to the list, the inverse change of variables
requires exactly
\begin{equation}\label{eq:residues49}
          Y\equiv1\bmod4,\qquad V\equiv2\bmod8,\qquad
          Y\equiv V\bmod3
\end{equation}
for \(Y,V\in R_T\). In fact \(P\equiv1\bmod12\) since \(x\)
is odd and \(x\equiv1\bmod3\). Thus \(u=(Y+1/P-2)/4\)
belongs to \(R_T\) precisely under the first condition. Then
\(V-10-16u\) vanishes modulo eight and three precisely under
the last two conditions.

\begin{lemma}\label{lem:gauss49}
Let \(D\) be a positive square supported on \(T\). Put \(Q=Dq\)
and suppose
\begin{equation}\label{eq:primes49}
     q,\quad A,\quad B=A+24Q,\quad r=A-dQ,\quad l=(d+18)Q-A
\end{equation}
are distinct primes greater than three with \(q,A,B\in T\),
\((AB,Q)=1\), \(Q\equiv2\bmod3\) and \(A\equiv1\bmod3\).
Then \(x=-A/Q\) has exactly one lift to \(X_n(R_T)\).
The least positive common denominator of its coordinates is
\(QAB\), independently of the other primes of \(T\).
\end{lemma}
\begin{proof}
Here \(P=AB/Q^2\), \(H_n(x)=rl/Q^2\) and \(x\equiv1\bmod3\).
Since \(D\equiv1\bmod24\), we have
\[
             (r,l)\equiv(5,1)\bmod8,\qquad
             (r,l)\equiv(1,2)\bmod3.
\]
For any lift, \(Q(Y+iV)\) is a Gaussian integer. Its norm is
\(rl\), and an odd prime of \(T\) dividing a reduced common
denominator of \(QY,QV\) would divide the sum of the two squared
numerators. As \(-1\) is a nonsquare there, both numerators
would be divisible by that prime.

Write \(r=a^2+b_1^2,\ l=c^2+h^2\) with \(a,c\) odd.
The sum of two squares theorem and unique factorisation in
\(\Z[i]\) give the sixteen distinct possibilities
\[
      \xi=\varepsilon(a+\delta i b_1)(c+\tau i h),\qquad
      \varepsilon\in\{\pm1,\pm i\},\quad \delta,\tau\in\{\pm1\}.
\]
We have \(b_1\equiv2\bmod4\), \(4\mid h\). To make the real
part of \(\xi/Q\) one modulo four, we must take a real sign.
Exactly one sign works, independent of \(\delta,\tau\), since
the real part before multiplication is \(ac\bmod4\).
The imaginary part divided by \(Q\) is two or six modulo eight.
Changing \(\delta\) changes it by four, and changing \(\tau\)
does not change it modulo eight. Hence exactly one \(\delta\)
works for both values of \(\tau\).

Modulo three exactly one component of \(a+\delta i b_1\) is zero,
and both components of \(c+\tau i h\) are nonzero. Multiplication
by the first factor permutes the two coordinates up to signs.
Changing \(\tau\) therefore interchanges equality and opposition
of the two nonzero coordinates. This leaves precisely one choice
satisfying~\eqref{eq:residues49}.

Finally \(Z=-(A+Q)/(3Q)\) has denominator \(Q\).
At \(A,B\) the term \(Q^2/(AB)\) has valuation \(-1\)
while \(Y\) is integral there, so \(u\) needs both primes.
All coordinates have denominator dividing \(QAB\), since
the factors two and three cancel by~\eqref{eq:residues49}.
\end{proof}

\subsection{Selecting five primes while adjoining only one entry}

We say a subset of the rational line is thin if it is contained
in a finite union of finite sets and rational images of curves
under dominant maps of degree at least two over \(\Q\). Here
the source of each image is integral and we take only rational
points where the map is defined. We will avoid successively more
such sets. For clarity, one can use just singletons and the tests
\begin{equation}\label{eq:thin49}
 \{x\in\Q:f(x,t)=0\ \text{for some }t\in\Q\},
 \qquad f\in\Q[X,T]\ \text{irreducible},\quad \deg_T f\ge2 .
\end{equation}
These sets are thin. They cover each thin set by finitely many
tests, by taking a primitive element of each function field and
adding the finitely many exceptional values at poles or omitted
points of the birational models. They are effectively enumerable
by polynomial factorisation. Each test on a rational \(x\) is
decidable by univariate rational root finding.

\begin{lemma}\label{lem:add49}
Let \(T\subseteq\mathcal P\) be finite, \(D\) a positive square
supported on \(T\) and \(n\ge0\). Given a lower bound and finitely
many of the preceding tests, one can effectively find primes
as in~\eqref{eq:primes49}, all above the bound, with
\[
 q,A,B\in\mathcal P\setminus T,\quad Dq\equiv2\bmod3,\quad
 A\equiv1\bmod3,\quad 4Q<r<7Q,\qquad Q=Dq,
\]
such that \(-A/Q\) passes none of the tests and
\begin{equation}\label{eq:add49}
       \mathcal U(T\cup\{q,A,B\})
             =\mathcal U(T)\sqcup\{-A/Q\}.
\end{equation}
We may also prescribe classes of \(q,A\) modulo an integer
coprime to six if all five forms are units in those classes.
\end{lemma}
\begin{proof}
Fix all the data. In the region \(N<q<2N,\ 4Dq<r<7Dq\)
choose a rectangular box with sides proportional to \(N\).
Impose \(q,A\equiv3\bmod8\), the two classes modulo three
and the additional classes. Then \(B\equiv3\bmod8\) and
the residues of \(r,l\) are those of Lemma~\ref{lem:gauss49}.
The five forms are pairwise nonproportional and positive,
with \(q<r<l<A<B\). At any other prime \(p\ge5\), taking
\(q=1\) excludes at most four classes of \(A\). Outside finitely
many primes we omit five distinct lines through the origin, so
the normalised local factor is \(1+O(p^{-2})\). The product
of local factors is positive.

Apply the prime linear forms theorem in the quantitative version
of Tao and Ter\"av\"ainen~\cite[Theorem 1.6]{TT36}, after
parametrising the progressions. All coefficients are fixed
in this application. Proper prime powers for each form cost
\(O(\sqrt N\log N)\) possible values, \(O(N)\) pairs per
value and weight \(O((\log N)^5)\) per pair. Thus there are
\(\gg N^2/(\log N)^5\) prime pairs. Pulling any of the given
tests back by \(x=-A/(Dq)\) gives a thin set of pairs. Indeed
\(\Q(q,A)=\Q(x)(q)\) is purely transcendental over \(\Q(x)\),
so each irreducible covering retains its degree. The exceptional
lines are harmless. The integral thin set bound of S.~D.~Cohen
in \href{https://www.math.mcgill.ca/~darmon/pub/Articles/Serre/c.pdf\#page=42}
{Serre, \emph{Topics in Galois Theory}, Theorem~3.4.4}
excludes at most \(O(N^{3/2}\log N)\) pairs.

We now remove pairs admitting unintended entries in the unit
list. For such an entry \(z\), the two numbers \(z/24\)
and \(-(z-24)/24\) sum to one. Their support is contained in
\(T\cup\{2,3,q,A,B\}\). This set has bounded cardinality
and all primes are \(O(N)\). By Lemma~\ref{lem:rad36} all
exponents in \(z,z-24\) are bounded by \(N^{o(1)}\), uniformly
over the box. There are \(N^{o(1)}\) choices of signs and
exponents. For each, replace the new prime positions by the
linear forms \(q,A,A+24Dq\), obtaining rational functions
\(f,g\). Unless \(f-g=24\) identically, clearing denominators
gives a nonzero polynomial of degree \(N^{o(1)}\). The
elementary grid bound gives \(O((1+k)N)\) for degree \(k\) zeros in the box,
by counting roots in one variable outside the zeros of a nonzero
coefficient. The total cost is \(N^{1+o(1)}\).

To analyse identities, put \(t=-A/(Dq)\) and view \(q,t\)
as independent. The two monomials are powers of \(q\) times
functions of \(t\). Comparison of Laurent coefficients in \(q\)
forces both powers to be zero. Constants use no new prime,
by unique factorisation of the three linear forms. Otherwise
\(f/24\) maps the projective \(t\)-line to the projective line
and the full inverse image of \(\{0,1,\infty\}\) lies in
\(\{0,24,\infty\}\). A degree \(h\) map would have ramification
at least \(3h-3\) over these values and total ramification
\(2h-2\). Hence \(h=1\). Permuting the three values gives
\[
     f=t,\quad 24-t,\quad \frac{24^2}{t},\quad
       \frac{24^2}{24-t},\quad \frac{24t}{t-24},\quad
       \frac{24(t-24)}{t}.
\]
At our pairs \(t,t-24\) are odd units. The last four values
are even at two, and \(24-t\equiv-1\bmod3\), leaving just \(t\).
This proves~\eqref{eq:add49} for the surviving pairs.

For any particular finite support, Gy\H ory and Yu's explicit
bound~\cite[Theorem 1]{GY36} for the normalised two-term unit
equation permits exhaustive computation of the list. Search
successively larger boxes and check the equality directly.
The two asymptotic estimates prove termination without a
computable rate of convergence.
\end{proof}

\subsection{Assigning points to outputs}

\begin{proof}[Proof of Theorem~\ref{th:interval49}]
Dovetail the computations for all \(i,e\), branching at each
fresh query and reusing the same answer on repetitions. Issue a
request at the first printing of a value on a branch. Store
the finite record of distinct queried bits and their answers up
to this step. Process each such finite history just once.
For fixed \(C,i,e\) each distinct output gives precisely one
request with a correct record, since the run for \(C\) is
deterministic. There are infinitely many requests overall.

Each request uses successive applications of Lemma~\ref{lem:add49},
one per recorded bit and one for the output. Number the applications
globally by \(s=1,2,\ldots\). Let \(U_0=\varnothing\). At step \(s\)
use the temporary support and the actual enlargement
\[
 T_s=U_{s-1}\cup\{p\in\mathcal P:p\le s\},\qquad
 U_s=U_{s-1}\cup\{q,A,B\}.
\]
Require the new primes to exceed \(2^{s^2}\) and every prime
of \(T_s\), with \(b(q)\ge3s\). Avoid the first \(s\) tests
of a fixed enumeration including all singletons and
\eqref{eq:thin49}. Additional progressions will be specified
below for the number field assertion.

For a bit \(C(j)=a\), use \(n=0,D=1\). Include \(q\) in
\(S_C\) precisely when \(C(j)=a\), and permanently omit this
triple's \(A,B\). For the output itself use \(n=n(i,e)\)
and take \(D\) to be the square of the product of this request's
bit primes \(q\), with empty product one. Include all three
new primes \(q,A,B\) in \(S_C\). Only the decision to include
individual bit primes uses the oracle.

Put \(\Omega=\bigcup_s U_s\). The lower bounds on new primes
give the two sparsity estimates. Simulating through application
\(p\) decides the role of any prime \(p\). For the injection
use a program which queries its input \(j\) and prints zero
on the yes branch alone. The construction eventually processes
this yes history whether or not \(j\in C\), giving the bit prime
sought.

At each application the identity~\eqref{eq:add49} also holds
with \(U_{s-1}\) in place of \(T_s\). The new entry needs
only old primes dividing \(D\) and the three new primes.
Any entry common to the lists for \(T_s\) and \(U_s\)
uses units supported on \(T_s\cap U_s=U_{s-1}\).
The initial list is empty and every rational unit pair uses
only finitely many primes. Hence these are all entries for
\(\Omega\). The units \(x,x-24\) for a new entry use
exactly the primes dividing \(DqAB\). In particular no bit
entry survives over \(S_C\), even for \(n=0\). An output entry
survives exactly when every recorded answer is correct.
The disjoint intervals isolate its unique index, and
Lemma~\ref{lem:gauss49} supplies precisely one point there.
Setting \(w=0\) lifts this point to \(M_n\), which admits
no other abscissae. This proves~\eqref{eq:count49}.

Each thin set is covered by finitely many tests, so it can
contain only finitely many selected abscissae. A proper closed
subset of the rational surface defined over \(\Q\) has thin
image under \(x\). Indeed a curve mapping with degree one
would give a rational section, hence a sum of two squares
equal to \(H_n(x)\) over \(\Q(x)\). Evaluation at a sufficiently
large positive real number contradicts this. Components with
constant image contribute finitely many values. This proves
the claimed density, also over extensions of \(\Q\), since a
polynomial vanishing on rational points can be expanded in a
\(\Q\)-basis of the span of its coefficients.

For finite changes within \(E\subseteq\mathcal P\), finish
the request containing step \(\max(E\cup\{1\})\), say at
step \(s_0\). Compute \(\mathcal U(U_{s_0}\cup E)\) and take a
bound above all interval indices met by this finite list.
For \(s>s_0\) we have \(U_{s-1}\cup E\subseteq T_s\), so
the same intersection argument works with \(E\) adjoined.
All prime factors for subsequent requests are outside \(E\).
Beyond the bound the surviving entries and their unique lifts
on \(X_n\) therefore coincide under every permitted change.
\end{proof}

\section[Four coordinates and quadratic fields]{What changes in four coordinates and in real quadratic fields}
\label{sec:quad49}

\subsection{Counting, density and a fourth square}

\begin{theorem}\label{th:dense49}
For the rings of Theorem~\ref{th:interval49}, every nonempty
fibre of \(M_n(R)\) over an admitted \(x\) is dense in the
corresponding real sphere. For each of \(X_n\) and \(M_n\)
the set of indices with Zariski dense \(R\)-points is
\(\Pi^0_2\)-complete relative to \(C\). For \(X_n\) it equals
the set of indices with infinitely many points. For \(M_n\)
infinitude alone is equivalent to nonemptiness.
\end{theorem}
\begin{proof}
An admitted \(x\) has \(H_n(x)>0\). Start with the vector
\((Y,V,0)\) from Lemma~\ref{lem:gauss49}. Take any inverted
prime \(p\), for instance the \(q\) of its triple. We have
\(p=a^2+2b_0^2\) with both entries nonzero. Indeed \(-2\)
is a square modulo \(p\), and \(\Z[\sqrt{-2}]\) is Euclidean
for the norm by rounding both coordinates, with squared
error at most \(1/4+2/4<1\). Thus \(p\) is reducible there
and a proper factor has norm \(p\).

For each of \(h=(1,1,0),(1,0,1)\) the map
\[
 z\longmapsto
 \frac{(a^2-2b_0^2)z+2b_0^2(h\cdot z)h+2ab_0(h\times z)}p
\]
is a rotation about \(h\), as is seen on the axis and its
perpendicular plane. Its nonreal eigenvalues are the ratio
\((a+b_0\sqrt{-2})/(a-b_0\sqrt{-2})\) and its inverse.
This ratio is not a root of unity, since the only ones in
\(\Q(\sqrt{-2})\) are the two signs. Each matrix has some
positive power equal to the identity modulo \(24\) over
\(\Z[1/p]\), by finiteness of the reduced matrix group.
These powers and their inverses preserve the three residue
conditions and hence give points over \(R\).

The closure of this group contains all rotations around each
axis by irrationality of the angles in turns. Conjugating the
second circle by a quarter turn about the first gives a third
axis independent of the first two. The product of the three
circles has invertible differential at the identity, since the
three infinitesimal rotations are independent. Hence the closure
is open in the connected group \(\mathrm{SO}(3)\) and equals it.
This proves the real density in each fibre.

Such a sphere is Zariski dense in its algebraic quadric,
by stereographic projection. Infinitely many distinct fibres
are Zariski dense in the threefold, since a proper closed subset
has only finitely many irreducible components of dimension two.
Finitely many fibres lie in a proper closed set. Theorem~\ref{th:interval49}
now identifies both density questions with infinitude of the
output set. This property has the form
\(\forall k\,\exists s\) with a \(C\)-decidable test of whether
\(k\) distinct outputs have appeared by step \(s\).
Conversely for a \(C\)-decidable predicate \(B(e,j,s)\),
print \(k\) as soon as witnesses have been found for every
\(j<k\). Infinitely many outputs occur precisely when
\(\forall j\,\exists s\,B(e,j,s)\), proving completeness.
\end{proof}

\begin{corollary}\label{cor:single49}
One recursive ring \(R\subseteq\Q\) as above suffices for all
computably enumerable subsets of \(\mathbb N\). For each such set
there is an integer polynomial in the input and three unknowns
having exactly one \(R\)-solution at its members and none elsewhere.
The same assertion for four unknowns holds with the number of
distinct first coordinates in place of the number of solutions.
In particular no algorithm decides either existence question
even with the stated promise.
\end{corollary}
\begin{proof}
Take the empty oracle. Fix a program index \(i\) that prints
zero just when it sees the input enumerated. Substitute \(n(i,e)\)
in~\eqref{eq:F49} and~\eqref{eq:G49}. Apply the count to a
nonrecursive computably enumerable set for the last assertion.
\end{proof}

\subsection{An integer formulation and its restriction}

\begin{theorem}\label{th:integer49}
There is a single recursive set \(S\subseteq\mathcal P\)
satisfying the two sparseness bounds for which the homogeneous
form
\[
        L_n(z,a,b,t)=t^6 F_n(z/t,a/t,b/t)
\]
has exactly \(\#W^\varnothing_{i,e}\) integer zeros with
\(t\) a product of three distinct primes in \(S\), for every
\(n=n(i,e)\). There is no condition on \(z,a,b\).
All the counted solutions are primitive. One can equivalently
ask for primitive solutions with \(t>0\) supported on \(S\).
\end{theorem}
\begin{proof}
In the proof of Theorem~\ref{th:interval49} run only the
empty-oracle computations, answering all questions negatively.
Use one triple per output, \(D=1\), and include every triple
in \(S\). All list, sparseness and avoidance arguments continue
to apply. Every \(R_S\)-solution has least common denominator
\(qAB\), a product of three distinct primes. An integer solution
with the required \(t\) divides through to such a point, so
\(qAB\mid t\), forcing equality. Conversely multiplication by
\(qAB\) gives its unique representative. Primitivity and the
equivalent description follow from minimality of the denominator.
\end{proof}

\begin{proposition}\label{prop:boundary49}
With only \(t>0\) and primitivity, \(L_n=0\) has infinitely
many integer solutions for every \(n\). In fact the single
choice \(x=-d-18\), \(Y=V=0\) already gives an explicit
rational solution for all \(n\).
\end{proposition}
\begin{proof}
The pole displayed has \(P\ne0\), and the inverse change is
defined over \(\Q\). Rational parametrisation gives infinitely
many rational points of the sphere. Clearing denominators
minimally gives the stated integral solutions. At \(t=0\)
there are further spurious zeros, including the line \(z=0\)
in the projective plane at infinity, by the leading form of
\eqref{eq:F49}.
\end{proof}

Thus positivity of the fourth coordinate together with a
coprimality test cannot replace the prime condition in this
equation. The latter is a computable restriction on the domain.
It has not been expressed by one equation in the same four
unrestricted integer variables.

\subsection{Simultaneous descent of the abscissa}

Write \(A_T(K)=\mathcal O_K[1/p:p\in T]\), where
\(\mathcal O_K\) denotes the maximal order. We give the unit
descent argument from the companion manuscript~\cite{Comp49}
to specify the hypotheses on the real quadratic fields.

\begin{lemma}\label{lem:units37}
Let \(p>10000\) be prime, \(p\equiv5\bmod8\),
and let three and every prime of \(T\subseteq\mathcal P\)
be inert in \(K=\Q(\sqrt p)\).
If two units \(x,y\) of \(A_T(K)\) both reduce to one
modulo three and \(x-y\in\Q^\times\), then
\(x,y\in R_T^\times\).
\end{lemma}
\begin{proof}
Choose the fundamental unit \(\epsilon>1\) at the
positive embedding. We first check that its norm is
\(-1\). Otherwise \(\epsilon=(a+b\sqrt p)/2\) with
\(a>2,b>0,\ a^2-pb^2=4\). If \(a\) is odd then
\(a+2,a-2\) are coprime and their product is \(pb^2\).
Thus one is a square and the other is \(p\) times a
square. Consequently
\[
          \delta=\frac{\sqrt{a+2}+\sqrt{a-2}}{2}
                    \in K,\qquad \delta^2=\epsilon .
\]
If \(a\) is even write \(a=2a', b=2b'\). Then
\(a'^2-pb'^2=1\) forces \(b'\) even by reduction
modulo four. The coprime integers \((a'\pm1)/2\)
have product \(p(b'/2)^2\), again giving
\(\delta\in K\) by the same displayed formula.
The square root of a unit in \(K\) is a unit if it
lies in \(K\), by integrality of the root and its
inverse. This contradicts the choice of \(\epsilon\).

Use a bar for conjugation and put
\(\rho=\epsilon/\bar\epsilon\). At an inert prime
\(l\equiv3\bmod8\), including three, the reduction
of \(\epsilon^l\) is \(\bar\epsilon\), so
\[
       \rho^{l+1}=1,\qquad
       \rho^{(l+1)/2}
       =(-1)^{(l+1)/2}\epsilon^{l+1}=-1
                     \quad\bmod l .
\]
Thus the order of \(\rho\) has two-part exactly
four. At three its order is four.

Write \(x=a_1\epsilon^k,\ y=a_2\epsilon^h\),
\(a_i\in R_T^\times\). Applying the preceding
calculation at three to the two ratios with their
conjugates shows \(4\mid k,h\). If either exponent
is zero the assertion follows from \(x-y\in\Q\).
Suppose both are nonzero. Define
\[
        D_j=\frac{\epsilon^j-\bar\epsilon^j}
                     {\epsilon-\bar\epsilon}.
\]
For \(j\ge1\) these are positive integers with
\(D_1=1,D_0=0\) and
\(D_{j+2}=\operatorname{Tr}(\epsilon)D_{j+1}+D_j\).
The trace exceeds one since
\(\epsilon-\bar\epsilon\ge\sqrt p\) and
\(\epsilon\bar\epsilon=-1\).
Thus the positive terms are strictly increasing.
Also \(|D_{-j}|=D_j\) and
\[
          \gcd(D_i,D_j)=D_{\gcd(i,j)}
                        \qquad(i,j>0).
\]
Indeed consecutive terms are coprime, and the recurrence
gives \(D_{a+b}=D_a D_{b+1}+D_{a-1}D_b\) for \(a\ge1\),
so the Euclidean algorithm on the indices proves the
identity.

Subtracting conjugates gives \(a_1D_k=a_2D_h\).
Put \(g=\gcd(|k|,|h|)\), so \(4\mid g\).
For \(j=|k|,|h|\), the integer \(D_j/D_g\)
is supported on \(T\), since the two quotients
are coprime and their ratio is a \(T\)-unit.
Write \(j_o,g_o\) for the odd parts. No prime
of \(T\) can divide \(D_{j_o}\), since such a
prime would give \(\rho^{j_o}=1\) in its residue
field. Thus \(D_{j_o}\mid D_g\), and the gcd
identity gives \(D_{j_o}=D_{g_o}\). Hence
\(j_o=g_o\). If \(j>g\), we then have \(2g\mid j\).
But
\[
       D_{2g}/D_g=\epsilon^g+\bar\epsilon^g>1
\]
cannot have a prime factor in \(T\). Such a prime
would give \(\rho^g=-1\), whereas the order of
\(\rho^g\) is odd. This is impossible because
\(D_{2g}/D_g\) divides \(D_j/D_g\). Therefore
\(|k|=|h|=g\).

If \(k=h\) the conjugate equality forces \(x=y\).
Otherwise \(h=-k\), and \(k\) is even. Hence
\(D_h=-D_k\), giving \(y=-\bar x\). This contradicts
the fact that both reduce to one modulo three.
\end{proof}

\begin{theorem}\label{th:fields49}
The constructions of Theorems~\ref{th:interval49}
and~\ref{th:integer49} may be made with a computable infinite
sequence of distinct real quadratic fields \(K\). For every
order \(\mathcal O\) in any of these fields, any selected support
\(S\) in the construction and every \(n\), extension from
\(R_S\) to \(\mathcal O[1/p:p\in S]\) preserves exactly the
sets of abscissae of both equations. In particular the same
existence and projected counting results hold in all these rings.
\end{theorem}
\begin{proof}
Use \(K=\Q(\sqrt{p_0})\) with \(p_0>10000\) prime and
\(p_0\equiv5\bmod8\). Before each application select one
new such \(p_0\), larger than all previous ones, making
three and all previously selected support primes inert.
This uses the Chinese remainder theorem and Dirichlet's
theorem with a nonsquare class at each of the finitely
many odd primes. Conversely, by quadratic reciprocity a
future prime is inert precisely when it is a nonsquare
modulo \(p_0\).

For each earlier or current \(p_0\) choose \(q\) a nonsquare
there and choose \(A,A+24Dq\) both nonsquares. With \(\chi\)
the quadratic character and \(c=24Dq\ne0\bmod p_0\),
the number of choices is at least
\[
 \frac14\sum_{a\bmod p_0}(1-\chi(a))(1-\chi(a+c))-2
                       =\frac{p_0-1}{4}-2.
\]
Here \(\sum_a\chi(a(a+c))=-1\) by substituting \(1+c/a\)
for \(a\ne0\). Exclude at most two more classes to keep
\(r,l\) nonzero. These progressions can all be imposed in
Lemma~\ref{lem:add49}.

Now any point in the larger ring gives two units \(x,x-24\)
congruent to one modulo three in the localised maximal order.
Lemma~\ref{lem:units37} makes these rational \(S\)-units.
The congruence descends by clearing denominators, and the
real embedding puts \(x\) in \(I_n\). The list construction
therefore supplies an original point over this \(x\). The
reverse inclusion follows from the inclusion of rings.
Only the abscissae descend in this argument. In particular
we make no uniqueness claim for the other coordinates over
a quadratic field.
\end{proof}

\begin{proposition}\label{prop:contrast49}
Even retaining three distinct prime factors and the residue
condition \(p\equiv3\bmod8\) does not suffice for the integer
form. For every \(n\), infinitely many primitive solutions
exist with \(t=qAB\) and \(q,A,B\in\mathcal P\) above any
prescribed bound. They may even be required to be inert
in any fixed finite subcollection of the real quadratic
fields of Theorem~\ref{th:fields49}.

For any finite list of allowable
prime factors given with \(n\), solubility with \(t>0\)
supported there is decidable, even if the list varies
computably with \(n\) and is arbitrarily long, provided
all its primes belong to \(\mathcal P\).
\end{proposition}
\begin{proof}
For the first assertion use \(T=\varnothing,D=1\) in
Lemma~\ref{lem:add49}, imposing the finitely many progressions
as in Theorem~\ref{th:fields49}. Increase the lower bound
after each choice. Lemma~\ref{lem:gauss49} then gives a point
with exactly the required least common denominator.

For the second assertion compute the finite unit list for
the given support by~\cite[Theorem 1]{GY36}. For
\(x\in I_n\) in that list let \(Q\) be its positive denominator.
The possible pairs \(QY,QV\) are integral by the nonsquare
argument in Lemma~\ref{lem:gauss49}, as their squared norm is
the integer \(Q^2H_n(x)\). Enumerate this finite circle and
check~\eqref{eq:residues49}. Clearing denominators now decides
the question. In particular a computable bound on the largest
prime needed on affirmative inputs of the nonrecursive
single-point family in Theorem~\ref{th:integer49} is impossible.
\end{proof}

\section[Exact counts in four variables]{Matching two pairs of units for an exact four-variable count}
\label{sec:pair49}

In \(M_n\) each output contributes a dense set on a sphere.
To count the points themselves in four variables we give each
admitted \(x\) a second pair of units. Its first entry \(y\)
will be large when \(x\) is close to an endpoint of \(I_n\).
The product of the distance and \(y\) must lie in \([24,42]\).
Arranging the sizes in advance prevents one output from using
the second pair of another.

Keep \(x,U,V,d,P\) from~\eqref{eq:change49}. For the fourth
unknown \(W\) put
\begin{align}
 y&=3W+1,\qquad s=-x-d,\qquad h=sy,\qquad M=P(x)P(y),\notag\\
 J_n(Z,u,v,W)&=(MU-1)^2+M^2\bigl(V^2-(h-24)(42-h)\bigr).
 \label{eq:pair49}
\end{align}
Write \(N_n\) for \(J_n=0\). The degree in the four unknowns
is twelve and the degree in \(n\) is two. Again \(M\) is a unit
at any solution. Over \(\Q\), coordinates \(y,h,Y=U-1/M,V\)
identify \(N_n\) with the open
\[
   (h-33)^2+Y^2+V^2=81,\qquad
          y\ne0,\quad P(y)P(-d-h/y)\ne0 .
\]
This is a smooth geometrically integral rational threefold.
Every polynomial map from the real affine line is constant,
since \(x,y\) must be polynomial units and \(Y,V\) are then
bounded. Thus no polynomial automorphism can remove the fourth
variable.

\begin{theorem}\label{th:pair49}
The same rings in Theorem~\ref{th:interval49} can be chosen
to satisfy, simultaneously for all oracles and inputs,
\[
          \#N_n(R)=\#X_n(R)=\#W^C_{i,e},\qquad n=n(i,e).
\]
Projection to \(x\) identifies the two point sets bijectively.
The pairs \((x,y)\) on \(N_n(R)\) meet each thin subset of
the rational plane in only finitely many points. Every infinite
subset of \(N_n(R)\) is Zariski dense in \(N_n\).
The one-bit rule, inverse injection and sparseness bounds still
hold. The four-coordinate sets are also stable under finite
changes as in Theorem~\ref{th:interval49}.
For the simultaneously chosen orders of Theorem~\ref{th:fields49}
the pairs \((x,y)\) on \(N_n\) are unchanged by extension
of the original ring. The full four-coordinate count is
asserted over the rational subrings.
\end{theorem}

\begin{example}\label{ex:pair49}
For \(n=0\), invert the five primes
\(83,10211,186187,431251,8219\). Put
\[
  x=-186187/10211,\qquad y=10211/83 .
\]
Then \(x-24=-431251/10211,\ y-24=8219/83\), and
\(h=2389/83\). The two circles have the representations
\begin{align*}
 10211^2 H_0(x)&=2389\cdot181409=(-9449)^2+18550^2,\\
 83^2(h-24)(42-h)&=397\cdot1097=647^2+(-130)^2.
\end{align*}
In the second line \(Y=647/83,V=-130/83\) satisfy
\eqref{eq:residues49}. With \(Z=-65466/10211,\ W=3376/83\)
the other coordinates are
\[
 u=\frac{79356689629581675}{54774262936432849},\qquad
 v=-\frac{79301694903142570}{54774262936432849}.
\]
This computes both lifts at the displayed entries.
\end{example}

\subsection{Two new entries and no others}

Use an old support \(T\) and a square \(D\) as before.
This time the independent integer variables in the prime
search are \(q,B,A\). We seek nine prime values
\begin{align}
 &q,\quad B,\quad A,\quad C_1=A+24DB,\quad E=B-24q,\notag\\
 &r_0=A-dDB,\quad l_0=(d+18)DB-A,\quad
 r=r_0-24Dq,\quad l=42Dq-r_0 .
 \label{eq:nine49}
\end{align}
Only the first five join the support. The two intended entries are
\[
                x_*=-A/(DB),\qquad y_*=B/q .
\]
We use \(C_1\) for the prime to distinguish it from the oracle.
Require
\begin{equation}\label{eq:box49}
 \begin{gathered}
 q\equiv B\equiv11\bmod24,\qquad A\equiv19\bmod24,\\
       B>100q,\qquad 28Dq<r_0<32Dq .
 \end{gathered}
\end{equation}
The ratio \(q/B\) can be made smaller than any specified
positive rational number.

\begin{lemma}\label{lem:nine49}
Given the preceding data, an arbitrary lower bound, and
finitely many thin set tests on \((x_*,y_*)\), one can
effectively achieve~\eqref{eq:nine49}--\eqref{eq:box49}
with all primes distinct and above the bound, avoiding the
tests and satisfying
\[
 \mathcal U(T\cup\{q,B,A,C_1,E\})
        =\mathcal U(T)\sqcup\{x_*,y_*\}.
\]
One can simultaneously require the first five primes to be
inert in the previously chosen fields of Theorem~\ref{th:fields49},
assuming their defining primes do not divide \(D\).
Additional fixed progressions at other primes are allowed if
all nine forms are units there.
\end{lemma}
\begin{proof}
All nine forms are pairwise nonproportional. Modulo eight
the first five are three and the two final pairs each have
residues \(5,1\). Modulo three the two final pairs have
residues \(1,2\). The first five are nonzero there.

At \(p\ge7\) take \(q=1\), choose \(B\ne0,24\), and avoid
at most six classes of \(A\). At five, \(D\) is a unit since
\(5\notin\mathcal P\). Put \(B=1\) and take \(q=1\) or \(3\).
In either case \(E\ne0\). For \(A/D\) we must avoid \(0,1\)
and
\[
                   d+\{0,3,-q,2q\}\pmod5 .
\]
For \(q=1\) the latter set misses \(d+1\), and for \(q=3\)
it misses \(d+4\). These two residues cannot both lie in
\(\{0,1\}\). This proves local admissibility.

At each defining prime \(p_0\) first choose \(q\) a nonsquare.
Choose \(B,E\) both nonsquares by the character count in
Theorem~\ref{th:fields49}. Use that count again for
\(A,C_1\), excluding at most four further classes for
the remaining forms. The choices at these fixed primes
can be combined with~\eqref{eq:box49}.

Take a box with all side lengths proportional to \(N\)
inside the open cone specified by these strict real
inequalities, with a further upper bound on \(q/B\)
if requested. Such a box exists by choosing \(q>0\),
then \(B/q\) large and then \(r_0/(Dq)\) strictly between
28 and 32 before dilating. All nine forms are positive
and comparable to \(N\) there. As in Lemma~\ref{lem:add49},
the prime linear forms theorem gives
\(\gg N^3/(\log N)^9\) triples. Equalities of distinct
forms remove \(O(N^2)\) triples, and proper prime powers
in the weighted count cost \(O(N^{5/2}(\log N)^{10})\).

For the plane use zero sets of nonzero polynomials and
rational root tests~\eqref{eq:thin49} with two base variables.
These effectively cover all thin sets by the same primitive
element argument, after adding proper closed subsets of the
base. Since
\[
              \Q(q,B,A)=\Q(x_*,y_*)(q),
\]
pullback preserves the covering degrees. Cohen's bound in
three variables removes \(O(N^{5/2}\log N)\) triples for
the prescribed tests. Tests on \(x_*\) alone can be included.

The exponent estimate and grid argument of Lemma~\ref{lem:add49}
now cost \(N^{2+o(1)}\) triples for all nonidentities.
For an identity \(f-g=24\) the common scaling variable
\(q\) again disappears. In the independent variables
\(x_*,y_*\) both functions are monomials up to constants
in \(x_*,x_*-24,y_*,y_*-24\), by substituting for
\(A,B,C_1,E\). If \(f\) is nonconstant in \(x_*\), work
over \(\Q(y_*)\). The three-point ramification argument
forces one of the same six transformations of \(x_*\),
with no dependence on \(y_*\). Otherwise use the same
argument in \(y_*\), or obtain an old entry.
Both new entries are one modulo three and both differences
from 24 are odd units. The same exclusions as before leave
only \(x_*,y_*\). Computing the two finite lists again
makes the search effective.
\end{proof}

\subsection{Preventing unwanted matches}

\begin{lemma}\label{lem:old49}
In Lemma~\ref{lem:nine49} one can require, for every
\(y\in\mathcal U(T)\) and every integer \(k\), that
\[
        \big((24k+\delta)y-24\big)\big(42-(24k+\delta)y\big)
                     \quad\text{is not a sum of two rational squares},
               \qquad \delta=r_0/(DB).
\]
\end{lemma}
\begin{proof}
We have \(0<\delta<32q/B<1\). A positive \(y\) in the old
list must exceed 24. Otherwise the two positive units
\(y,24-y\) each reduce to one or three modulo eight, which
precludes their sum being 24. For positive \(y\), the interval
condition \((24k+\delta)y\in[24,42]\) therefore requires \(k=0\).
Make \(32q/B<24/y\) for each such \(y\).

For each negative \(y\) only finitely many \(k<0\) can meet
the interval for some \(0<\delta<1\), and these can be listed.
For each such pair put \(c=24/y-24k\). Then \(c>0\), as
\(\delta\le c\) is necessary. Also \(c\ne18\), since otherwise
\(y=4/(4k+3)\) is not a unit at two. Choose a fresh, sufficiently
large prime \(p\equiv3\bmod4\) at which \(D,y,c,18-c,d+c,d+c+24\)
are units. Prescribe
\[
               B\equiv1,\qquad A\equiv D(d+c+p)\pmod{p^2}.
\]
Thus \(\delta\equiv c+p\bmod p^2\). For the remaining variable
\(q\) avoid the at most four classes modulo \(p\) at which
\(q,E,r,l\) vanish. Every form is now a unit at \(p\).
The first factor in the lemma has valuation one, while the
second is 18 modulo \(p\), a unit. This rules out a rational
sum of two squares. Use distinct primes for all these pairs
and apply Lemma~\ref{lem:nine49} with the combined progressions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pair49}]
Repeat the construction of Theorem~\ref{th:interval49}
using Lemmas~\ref{lem:nine49} and~\ref{lem:old49} on each
temporary support. Add the first five primes in~\eqref{eq:nine49}
to the master set at every step, replacing \(3s\) in the
sparseness condition by five times the step number.
Use all earlier inertness conditions and avoid successively
the first tests on the rational plane. Require the successive
ratios \(\tau_j=q_j/B_j\) to decrease by a factor greater
than two. For a bit step use only \(q_j\) conditionally in the
actual support and omit the other four. For an output include
all five primes and use the same squared product \(D\) of
the corresponding bit primes.

By the intersection argument the master list consists of
\[
       x_j=-d_{n_j}-\delta_j,\qquad y_j=1/\tau_j,
       \qquad 28\tau_j<\delta_j<32\tau_j,\qquad
       d_m=24m+18
\]
from all steps \(j\). The positive entries exceed 100 and
the negative ones are less than \(-18\). At a solution of
\(J_n=0\) both \(x,y\) are on this list. Since
\(24\le(-x-d_n)y\le42\), we have \(|x+d_n|\le42/18\).
Thus \(x=x_j\) with \(n_j=n\). The sign now gives
\(y=y_k>0\). But
\[
 \delta_j y_k\in
 \begin{cases}
 (0,16) & k<j,\\
 (28,32)& k=j,\\
 (56,\infty)& k>j .
 \end{cases}
\]
It follows that \(k=j\), as required.

Over \(x_j\) the ternary lift follows from
Lemma~\ref{lem:gauss49} with \(B\) in place of its \(q\)
and prime pair \(r_0,l_0\). For the four-variable lift,
\[
   M=\frac{AC_1 E}{D^2Bq^2},\qquad
   (h-24)(42-h)=\frac{rl}{(Dq)^2}.
\]
Here \(M\equiv1\bmod12\), so the residue conditions on
\(Y=U-1/M,V\) are still~\eqref{eq:residues49}.
The Gaussian integer argument of Lemma~\ref{lem:gauss49}
applies verbatim to \(Dq(Y+iV)\) using the residues of
\(r,l\). There is exactly one lift. Its least common
denominator is \(DBqAC_1E\), since \(Z,W\) require \(DB,q\)
respectively and \(u\) requires \(A,C_1,E\) by the poles of
\(1/M\). The ternary denominator is \(DBAC_1\). Hence neither
lift survives at a bit step, and both lifts of an output
survive exactly for a correct record. This gives the counts.
For extension to the stated orders, apply Lemma~\ref{lem:units37}
separately to both pairs of units and use a real embedding for
the interval. Matching on the original list uses only these
conditions, proving the assertion on \((x,y)\).

The plane tests ensure the asserted finiteness of intersections.
For a proper closed subset of \(N_n\), its projection to
the plane is thin on rational points. A component dominating
the plane has dimension two. Degree one would give a rational
section, expressing \((h-24)(42-h)\) as a sum of two squares
in \(\Q(x,y)\). This contradicts negativity on a nonempty real
open set. Components of higher degree and nondominant components
give thin images. This proves Zariski density as before.

Finally allow changes in a finite set of primes. Finish the
first request reaching the step numbered by the largest prime
in that set, as in Theorem~\ref{th:interval49}, and compute
the whole old list for the enlarged support at that time.
All later entries have absolute value at least 18, so we have
a computable positive lower bound for the absolute value of
every possible \(y\), using also the finite old list. For large
\(n\) this excludes all old \(x\) by \(|x+d_n|\le42/|y|\).
A later positive \(x\) cannot occur for large \(n\) by the
same bound. A later negative \(x_j\) paired with any old \(y\)
is excluded by Lemma~\ref{lem:old49} at step \(j\) with
\(k=n_j-n\), since its temporary support includes the enlarged
old support. The remaining pairs match as before. All primes
of later requests are unaffected, and the uniqueness argument
works over the modified support. This proves stability with
an effective threshold.
\end{proof}

\begin{corollary}\label{cor:together49}
On a single recursive subring of \(\Q\) one can realise any
computably enumerable set by each of two polynomial families
in the raw input, with respectively three and four unknowns
and at most one solution in either case. For both families
the set of indices having infinitely many points and the set
having Zariski dense points coincide and are \(\Pi^0_2\)-complete
when the program index also varies.
\end{corollary}
\begin{proof}
Take \(C=\varnothing\) in Theorem~\ref{th:pair49}. For the
first statement use the program of Corollary~\ref{cor:single49}.
For the second use all programs, as in Theorem~\ref{th:dense49}.
\end{proof}

These counts refer to the rings selected in the construction.
Over \(\Z\) neither pair of units at distance 24 is possible.
Over \(\Q\) the displayed parametrisations give infinitely many
points at every input. Both endpoints therefore lose the encoded
decision problem.

\subsection{Changing one prime in the integer formulation}

There is a distinction between requiring three allowed
prime factors in Theorem~\ref{th:integer49} and checking only two,
even with fine congruence information on the third.
Write \(\mathcal Z_n(S)\) for the ordered integer solutions
counted there. We arrange the following statement for the same
recursive set and the same equations in three and four variables.

\begin{theorem}\label{th:replace49}
One can choose \(S\) in Theorem~\ref{th:integer49} and disjoint
recursive sets \(B_n\) of primes outside \(S\), with recursive
union and computable labels, as follows.
\begin{enumerate}
\item Each \(p\in B_n\) gives a primitive solution \(v_p\)
of \(L_n=0\) with last coordinate \(pab\) for distinct
\(a,b\in S\). For every subset \(H\) of the union and
every \(n\) we have the disjoint union
\[
           \mathcal Z_n(S\cup H)
                  =\mathcal Z_n(S)\sqcup\{v_p:p\in H\cap B_n\}.
\]
The sets of solutions on \(X_n\) and \(N_n\) over \(R_S\)
likewise gain one point per such prime, and no other points.
\item Given any \(n\), modulus \(m\ge1\), lower bound, rank
\(j\in\{1,2,3\}\) and rational \(\epsilon>0\), there are
infinitely many such \(p\in B_n\) of rank \(j\) among the
increasingly ordered factors of \(pab\) for which some
\(p'\in S\) satisfies
\[
     p\equiv p'\bmod m,\qquad p<p'<(1+\epsilon)p ,
\]
with \(p'\) of the same rank among the factors of \(p'ab\).
All four primes can be required to exceed the given bound and
to be coprime to \(m\). The resulting projective solutions
are Zariski dense in the projective closure of \(X_n\).
\end{enumerate}
\end{theorem}
\begin{proof}
Use the paired construction with the empty oracle, following
only actual computations as in Theorem~\ref{th:integer49}.
Thus \(D=1\) throughout. Retain all five support primes at
ordinary output steps. Interleave additional steps processing
every \((n,m,j,\epsilon)\) infinitely often. They enter the
same master support and obey all size, thin set, field and
old-entry conditions. Use a lower bound larger than \(m\)
and use six times the step number for the budget.

At an additional step let \(p\) be the \(j\)-th of the three
forms \(B<A<C_1\). We adjoin one extra independent prime \(p'\)
at the same step. We explain why the two-entry lemma still
holds, including the option of this extra prime in the support.
Take the box of Lemma~\ref{lem:nine49}, adding the fourth real
coordinate \(p'\) with the displayed strict inequalities and
with \(p'\) less than the next factor if there is one.
The enlarged open cone contains a box of side lengths
proportional to \(N\). At all primes dividing \(m\) simply
use the classes already chosen for \(p\) also for \(p'\),
to the required powers. At two and three and at each earlier
field prime the same convention preserves all conditions.
At the other primes with fixed progressions again copy the
class of \(p\). At each remaining prime the new independent
variable can avoid zero. The ten forms have pairwise
nonproportional linear parts, so the prime estimate now gives
\(\gg N^4/(\log N)^{10}\) choices after removing equalities
and proper prime powers. Thin set exclusions on \((x_*,y_*)\)
cost \(O(N^{7/2}\log N)\) by the same argument with two
independent transcendental variables. The grid bound for
nonidentities costs \(N^{3+o(1)}\). In an identity \(f-g=24\)
comparison of Laurent powers of the independent \(p'\)
forces both its exponents to be zero. Hence there are still
exactly the same two new entries. This verifies every change
to the lemma. The finite list test again makes the search
effective.

Put \(p'\) and the four primes of the original five other
than \(p\) into \(S\). Reserve \(p\) for \(B_n\). The labels
are computable by the increasing lower bounds. At this step
\(x\) needs precisely \(B,A,C_1\) as support for its unit
pair, hence survives just when \(p\in H\). In that case
\(y\) also survives since its support is \(B,q,E\). When
\(p\notin H\), a surviving \(y\) cannot pair with any other
\(x\), by the matching argument in the master list. The
least ternary denominator is \(BA C_1\), which proves (i)
by minimal clearing of denominators. The infinitely repeated
tasks give (ii). Their \(x\)-values meet each thin set only
finitely often. The density argument of Theorem~\ref{th:interval49}
applies to their affine points and hence to their projective
representatives.
\end{proof}

\begin{example}
The ordered factors in the ternary case of
Example~\ref{ex:pair49} admit the comparison
\[
 (10211,186187,431251)\equiv (10331,186187,431251)\pmod{120}.
\]
Only the first factor changes, from \(10211\) to \(10331\). The latter is prime, has the same residues at
eight, three and five and remains smaller than \(186187\).
The two largest factors are unchanged. This illustrates the
test on the factors alone. It does not assert that either
triple has been selected by the infinite construction.
\end{example}

\begin{corollary}\label{cor:twoallowed49}
For this \(S\), order the three prime factors of \(t\) by size.
Use a test accepting all triples of distinct primes of \(S\)
which has the full values of two specified factors and only
the residue class of the remaining factor modulo \(m\).
The positions and modulus may depend on the input. Then every
input has infinitely many primitive solutions accepted by the
test, even when all factors must exceed a given bound.
\end{corollary}
\begin{proof}
Use the two ordered triples of Theorem~\ref{th:replace49}
with the uninspected position as \(j\). The inspected data
agree, while \(p\notin S\). The theorem even permits avoiding
any prescribed proper projective closed subset of the solution
variety.
\end{proof}

This obstruction concerns the displayed form and tests with
the stated acceptance property. It does not rule out different
equations, a test of all three primes, or a reduction in which
even the admissible triples need not all pass.

\section*{Reproducing the example}
Run \texttt{python3 -B checks/check\_unit49.py} in the source
directory. The script enumerates representations in seven cases
and checks the congruences, denominators, equations and primitive
coordinates with integer and rational arithmetic. Its output
is recorded in \texttt{checks/unit49.json}. The companion script
\texttt{checks/check\_pair49.py} checks the seven paired
examples in \texttt{checks/pair49.json} and all 42 cross
products of their ratios. It also verifies local data at five,
60 local valuation tests and 63 prime substitutions.
The examples do
not certify the global unit list or the asymptotic prime count.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}